\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.05in,top=1in,bottom=1.04in,footskip=.43in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{xcolor,booktabs,array,longtable,calc}
\usepackage{enumitem}
\usepackage{titlesec}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{132D44}
\definecolor{linkblue}{HTML}{135A80}
\hypersetup{colorlinks=true,urlcolor=linkblue,linkcolor=linkblue,
  pdfauthor={Joshua Nunley},pdftitle={Approximating slice rank with certificates and matching Unique Games hardness}}
\titleformat{\section}{\large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{14pt plus 3pt minus 3pt}{5pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt minus 2pt}{3pt}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\setlist{leftmargin=*,itemsep=1.5pt,topsep=2pt}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Approximating slice rank with certificates and matching Unique Games hardness\par}
\vspace{6pt}
{\large Joshua Nunley\par}
{\small Research preprint\enspace$\cdot$\enspace 18 December 2026\enspace$\cdot$\enspace v0.1.0\par}
\end{center}
\begingroup
\small
\leftskip=1em \rightskip=1em
\textbf{Abstract.} A slice of a tensor separates one index from all the others. We give a deterministic polynomial-time algorithm that decomposes a rational tensor of order \(d\ge2\) into at most \(d/2\) times the minimum number of slices, even when the optimum may use arbitrary complex coefficients. It returns a checkable lower bound as well. The key step turns a scaling with small determinant-normalized energy into short integer rows, then into actual slices. For each fixed \(d\ge3\), every strictly better factor is hard under the bipartite Unique Games promise, already for binary tensors supported on an integer zero-sum plane. Independently, a parity gadget gives NP-hardness below \(7/6\). Both reductions work over every field. We give Lean proofs of the mathematical guarantees and reductions, with external hardness assumptions and a separate bit-complexity analysis.\par
\textbf{AI disclosure.} OpenAI Codex (GPT-6) contributed substantially to the mathematics, proofs, software and writing. Independent human verification and peer review are outstanding. Section 25.1 describes the division of work.\par
\href{https://github.com/joshnunley/slice-rank-approximation/tree/v0.1.0}{Source release, proof files and verification instructions.}\par
\endgroup
\section{1. Why ask for the slices?}

Consider the dense array \[
             T_{ijk}=1+[i=k]+[j=k],\qquad 1\le i,j,k\le4.
\] Each of its three matrix flattenings has rank four. For example, fixing \(j\) in the first flattening gives a block of the form \(I+\mathbf1 v^\top\) with \(v\) positive. Taking \(i=j\) in the third gives \(2I+\mathbf1\mathbf1^\top\). Yet two slices suffice. Put \(1+[i=k]\) in the slice constant in \(j\), and \([j=k]\) in the slice constant in \(i\). A single slice would force one of the flattenings to have rank one.

The choice of which indices to separate can change from term to term. The algorithm finds such a choice together with the coefficients. For this example the implementation certifies the exact answer two. The formal guarantee applies even when the answer is much larger and the returned interval has positive width.

The proofs take three routes. Sections 2--8 give the certificate algorithm. Sections 9--11 give the direct parity gap. Sections 12--24 prove the sharp transfer from Unique Games. The last two routes share a support lemma. The algorithm and the sharp reduction share a family of balanced integer thresholds.

\section{2. Statements and conventions}

Write \(x=(x_1,\ldots,x_d)\in\prod_i A_i\) with \(1\le n_i=|A_i|<\infty\). Over a field \(K\), a slice in mode \(i\) is a product \(a(x_i)b(x_{-i})\) of functions with values in \(K\). Write \(S_K(T)\) for the least number of slices summing to \(T\). The zero tensor has length zero. We allow zero terms for padding. The input is dense, with dimensions and rational coefficients in binary. The cost of writing the dimensions is included even for singleton modes.

\textbf{Theorem A (constructive upper bound).} For \(d\ge2\), a deterministic polynomial-time algorithm on rational \(T\) returns integers \(k,u\), a list of \(u\) rational slices summing to \(T\), and evidence for the first inequality in \[
           k\ \le\ S_K(T)\ \le\ u\ \le\ \lfloor dk/2\rfloor
           \quad\text{for every field }K\text{ of characteristic zero}.
\] One output works for all these fields. The algorithm is uniform in \(d\). At order two it computes matrix rank. Its guarantee concerns the length of an exact decomposition. No approximation of the entries is allowed.

Call a support \textbf{on a plane} if there are injective integer labels \(\ell_i:A_i\to\mathbb Z\) with \(\sum_i\ell_i(x_i)=0\) on every supported tuple. The support need not fill this plane. Empty coordinates can be retained. Binary means entries zero or one interpreted in the field, including in characteristic two.

\textbf{Theorem B (parity).} Fix \(d\ge3\) and a rational \(1\le r<7/6\). It is NP-hard, given a binary tensor on a plane and a positive integer \(B\), to distinguish \(S_K(T)\le B\) from \(S_K(T)>rB\). The reduction is simultaneous over all fields.

\textbf{Theorem C (sharp transfer).} For each fixed \(d\ge3\) and rational \(1\le r<d/2\), there are positive game tolerances \(\eta,\xi\) for which the ordinary bipartite Unique Games promise in §12 reduces to the same distinction, simultaneously over all fields, in polynomial time for every fixed alphabet.

In particular the lower bound under that promise already holds for estimating a number in \([S_K(T),rS_K(T)]\). Theorem B uses published parity hardness and stands independently of any Unique Games premise.

\section{3. What has to be added to known results?}

\subsection{From a value to a decomposition}

Derksen {[}1, Proposition 4.9 and Theorem 5.2{]} relates slice rank to \(G\)-stable rank and gives a scaling formula over the complex numbers. The familiar comparison is \[
              \operatorname{rk}^G(T)\le S(T)
                       \le (d/2)\operatorname{rk}^G(T).
\] Doğan, Sakabe and Walter {[}2, Theorems 1.7 and 7.12{]} give first-order iteration bounds for approximating the reciprocal invariant. Tensor scaling by local improvements has an extensive history, including Bürgisser et al. {[}3{]}. Thus the numerical factor and the idea of optimizing local spectra have precedents.

A near-optimal value alone does not specify rational factors. Here we use the \emph{unsuccessful} search for a flat tensor to find them. An integer entry in a new basis, if nonzero, has magnitude at least one. This turns the lengths of short rows in the inverse scaling into a fractional cover. The determinant in the descent potential pays for the total length bound. This is the step that lets us stop after polynomially many updates and return the slices.

\subsection{From partite covers to a plane}

Tao and Sawin {[}4, Proposition 4{]} relate slice rank to covers on antichains. Bläser et al. {[}5, §8{]} prove NP-hardness for exact slice rank. For unrestricted \(d\)-partite \(d\)-uniform vertex cover, Lovász\textquotesingle s \(d/2\) rounding and the matching Unique Games hardness are discussed by Guruswami and Saket {[}6, Theorems 1 and 10{]}. Their work and the strict constraint framework of Kumar et al. {[}7{]} motivate the weighted test below.

Bläser et al. {[}5, §2.1{]} also credit an unpublished order-four hardness argument to Harsha, Potukuchi and Srinivasan. The remaining restriction matters. A partite edge set can have comparable elements in every choice of orders. Giving each edge a private coordinate solves that problem but costs a mode. For the sharp constant we must keep all \(d\) modes. Our reduction first proves a quantitative statement for fractional probabilities of leaving vertices uncovered. A cyclic construction then converts it to an unweighted zero-sum support.

This comparison identifies the parts that need proofs here. It does not establish priority.

\section{4. A certificate for the lower endpoint}

Clear denominators by a positive common multiple. Nonzero scalar multiplication preserves slice length. Write \(T\) for the resulting integer tensor and assume \(T\ne0\). A frame \(g\) consists of square matrices \(g_i\) acting in their respective modes. Write \(X=gT\) for their simultaneous action and \(X_i\) for its flattening with rows indexed by \(A_i\).

For a nonzero \textbf{real} image \(X\), put \[
      E=\|X\|_F^2,\qquad H_i=X_iX_i^\top/E.
\] Every \(H_i\) is positive semidefinite of trace one. Call the image flat at \(\theta\) if \(H_i\preceq\theta I\) for every \(i\).

\textbf{Flatness lemma.} If \(X\) is flat at \(\theta\), then \(1\le\theta m\) for every decomposition of \(T\) into \(m\) slices over any characteristic-zero field. The matrices \(g_i\) may be singular.

First pass to complex coefficients. The finitely many coefficients of the two factors in each proposed slice generate a finitely generated \(\mathbb Q\)-algebra inside the field. A maximal ideal gives a residue field finite over \(\mathbb Q\) by Zariski\textquotesingle s lemma. Embed it into \(\mathbb C\). The resulting homomorphism preserves every entry equality, including those with rational right side. It may annihilate some factors, which can only help.

Apply \(g\) to the decomposition. Each vector factor transforms by its own mode matrix, and the remaining matrices act on the other factor. For each mode choose a unitary basis in which the span of its transformed vector factors occupies the first \(m_i\) coordinates, with \(\sum_i m_i\le m\). Every nonzero entry in the new bases uses one of these chosen coordinates. Otherwise every term vanishes there.

Unitary transformations preserve total energy. Each chosen row in mode \(i\) contributes at most \(\theta E\). Indeed the other modes act unitarily, and the real quadratic form bound also holds for complex vectors by separating real and imaginary parts. Adding the row energies counts each nonzero entry at least once. Thus \(E\le\theta E\sum_i m_i\).

Consequently a single nonzero flat image with \(\theta<1/k\) rules out \(k\) slices. Verifying it requires only matrix arithmetic and tests for positive semidefiniteness.

\section{5. Search by rank-one contractions}

Try \(k=1,2,\ldots,\min_i n_i-1\), restarting at \(g_i=I\) each time. Earlier flat images certify \(S_K(T)\ge k\) at the start of trial \(k\). For the first trial this follows from nonvanishing. In the current trial set \[
 r=k+\frac1{2d},\quad
 W=k(2dk+1),\quad \Delta=\frac1k-\frac1r=\frac1W,\quad
 \theta=\frac1r+\frac{\Delta}2.
\] If the image is flat at \(\theta\), save the frame and advance to the next trial. Otherwise take a mode and a nonzero integral column \(v\) such that \[
       \lambda=\frac{v^\top H_i v}{v^\top v}>\frac1r+\frac{\Delta}4,
       \qquad \|v\|_\infty\le64 n_i W .
\] Section 6 gives the construction. Left multiply \(g_i\) by \(I-\alpha vv^\top/(v^\top v)\) with \(\alpha=\Delta/16\). The new factor contracts every vector and has determinant \(1-\alpha\). With \(D_g=\prod_i\det g_i\), the potential and its exact increment are \[
 \begin{aligned}
 \Phi&=r\log E-2\log D_g,\\
 \Phi'-\Phi&=r\log(1-(2\alpha-\alpha^2)\lambda)-2\log(1-\alpha).
 \end{aligned}
\] Indeed the squared component in the direction \(v\) accounts for \(\lambda E\) of the energy. Its multiplier becomes \((1-\alpha)^2\). All iterates are invertible contractions with positive determinants.

For \(0<\alpha\le1/3\), \(-\log(1-\alpha)\le\alpha+3\alpha^2/2\) by bounding the logarithm of the reciprocal. Using \(\log(1-u)\le-u\) and \(\lambda\le1\), the increment is at most \[
 r(-\alpha\Delta/2+\alpha^2)+3\alpha^2
 \ \le\ -\Delta^2/64.
\] The last step uses \(r\ge1\) and the stated step size. The search stops for extraction once \(\Phi<-H\log 2\), where \(H=\sum_i(4n_i^2+n_i)\).

\section{6. Exact choices and stopping time}

\subsection{A short direction}

Test each rational matrix \(\theta I-H_i\) by symmetric elimination. A negative leading diagonal gives a coordinate witness. For a zero diagonal with nonzero off-diagonal \(b\), the two-coordinate form \(2bxy+cy^2\) is negative at \(y=1\), \(x=-(c+1)/(2b)\). Discard an all-zero row and column. For a positive pivot take the Schur complement, lifting a negative direction by minimizing in the eliminated variable. Completing the square proves the test in both directions.

Rescale a violating column \(w\) so that \(\|w\|_\infty=64n_i W\) and round each entry within one unit, staying inside this box. Then \(\|v-w\|\le e\|w\|\) with \(e=\Delta/64\). Since \(0\preceq H_i\preceq I\), \[
 v^\top H_i v\ge(1-e)w^\top H_iw-e\|w\|^2,\qquad
 \|v\|^2\le(1+3e)\|w\|^2 .
\] The first bound follows by applying \(2ab\le ea^2+b^2/e\) to the cross term. Since \((1-e)\theta-e\ge(1+3e)(\theta-16e)\) and \(\theta\le1\), this gives the required strict inequality.

\subsection{An optional acceleration}

The implementation also tries \(\alpha=2^{-j}\) for \(1\le j\le8\). Include the proved step and minimize \[
        \frac{(1-(2\alpha-\alpha^2)\lambda)^{2dk+1}}{(1-\alpha)^{4d}}.
\] Its logarithm equals \(2d\) times the increment. This comparison uses exact rational arithmetic. Up to four applications of \(H_i\) to the initial direction are also tried, always retaining a best quotient before rounding.

\subsection{The cap}

Let \(b\) be the binary length of \(\sum_x T(x)^2\). Initially \(\Phi\le(k+1)b\). After at most \[
                       64W^2\big((k+1)b+H+1\big)
\] updates the potential must be below the extraction threshold unless a flat image has already ended the trial. Testing \(E^{2dk+1}2^{2dH}<D_g^{4d}\) suffices. No numerical logarithm is used.

\section{7. Recovering a basis from low energy}

Suppose \(\Phi<-H\log 2\). Work first with one mode matrix \(g\) of dimension \(n\). Use independent rows \(b_j=z_jg^{-1}\), \(z_j\in\mathbb Z^n\), with \[
         \|b_j\|\ge1,\qquad
         (\det g)^2\prod_j\|b_j\|^2\le2^{4n^2}.                 \tag{1}
\] The first inequality follows from \(\|b_jg\|\le\|b_j\|\) and \(z_j\ne0\). There are two useful ways to get the second.

\textbf{Existence for real contractions with positive determinant.} In the lattice of rows \(\mathbb Z^n g^{-1}\) choose successively a shortest row outside the span of its predecessors. A minimum exists since a norm bound bounds every coordinate of the integral preimage. Let \(\lambda_j\) be the chosen lengths. Use orthonormal coordinates adapted to these successive spans. If a lattice row \(v\) has nonzero coordinate \(j\), then \(\|v\|\ge\lambda_j\).

Stretch coordinate \(j\) by \(2^n/\lambda_j\). The stretched lattice avoids the closed unit cube except at zero. Otherwise each coordinate before stretching has square at most \(\|v\|^2/4^n\), impossible for nonzero \(v\) since \(n<4^n\). Minkowski\textquotesingle s first convex body theorem gives covolume at least one. Consequently \[
              1\le\frac{2^{n^2}}{(\det g)\prod_j\lambda_j}.
\] Squaring gives room to spare in (1). The proof uses only independence. The shortest rows need not generate the lattice over the integers.

\textbf{Efficient computation for rational input.} Clear the denominators of \(g^{-1}\), use classical LLL reduction with parameter \(3/4\), then divide the reduced rows by the same scalar. The length product estimate {[}8, Proposition 1.6, (1.8){]} gives \(2^{n(n-1)/2}\) on the right of (1). The integer operations give the rows \(z_j\), or simply compute \(b_jg\). The complexity input is {[}8, Proposition 1.26{]}. The Lean existence proof above avoids invoking the implementation of lattice reduction.

\subsection{7.1. An integer entry has a minimum cost}

Use (1) in every mode. Assemble the rows into \(B_i\) and \(Z_i\) so that \(B_ig_i=Z_i\). The tensor \[
                       Y=ZT=BX
\] is integral and nonzero. Here a list of matrices acts on all modes. Give row \(j\) in mode \(i\) the integer price \[
                    a_{ij}=\lceil\log_2\|b_{ij}\|^2\rceil .
\] All prices are nonnegative. Rounding costs at most one per row, so summing (1) in logarithms gives \[
        \sum_{i,j}a_{ij} \le H-2\log_2 D_g
                          < -r\log_2 E.                       \tag{2}
\] The strict inequality is precisely the stopping condition.

For any \(x\) in the support of \(Y\), apply Cauchy--Schwarz to the contraction of \(X\) against the tensor product of the selected rows. This gives \[
             1\le |Y(x)|^2
                 \le E\prod_i\|b_{i,x_i}\|^2
                 \le E\,2^{\sum_i a_{i,x_i}}.                \tag{3}
\] The first inequality is where the change to an integer basis matters. The support can be entirely different from the input support.

Take \(M=\min_{Y(x)\ne0}\sum_i a_{i,x_i}\). From (2) and (3), \[
   0\le\sum_{i,j}a_{ij}< -r\log_2 E\le r M .
\] Thus \(M>0\), and \(w_{ij}=a_{ij}/M\) is a fractional cover of total cost below \(r\). A fractional cover assigns nonnegative weights to the coordinates so every active tuple sees at least one unit in total.

The formal proof can instead normalize the prices \(a_{ij}\log 2\) by \(-\log E\). The minimum in the actual calculation avoids logarithms and only decreases the weights. One can use the same reasoning whenever a proposed frame and independent integer rows pass the displayed inequalities, regardless of how they were found.

\section{8. From fractional prices to rational slices}

\textbf{Balanced thresholds.} For any \(L\ge1\) and \(d\ge2\) there are \(d\) permutations \(p_i\) of the integers in \([-L,L]\) with \(\sum_i p_i(t)=0\) for every \(t\). Use pairs \((t,-t)\). For odd \(d\) start with \[
 (t,y,-t-y),\qquad
 y=\begin{cases}t+L&t\le0,\\t-L-1&t>0.\end{cases}
\] The two branches of \(y\) cover complementary intervals. The third entries run through the two parity classes in reverse order. Append pairs as needed.

Set \(n=\sum_i n_i\) and \(L=2n+1\). At row \(t\), choose coordinate \((i,j)\) when \[
                          dLw_{ij}\ge L+p_i(t).
\] The thresholds on the right sum to \(dL\), so every row covers every active tuple. Under uniform \(t\) a coordinate is chosen with probability at most \((dLw_{ij}+1)/(2L+1)\). The average cover size is at most \[
 \frac{dLr+n}{2L+1}
       \le\frac{dk}2+\frac{L/2+n}{2L+1}
       <\frac{dk}2+\frac12 .
\] Some integral size is at most \(\lfloor dk/2\rfloor\), including when \(dk\) is odd. Enumerate the rows. This finite variant of partite cover rounding accounts for the slack \(r-k\) in §5.

\textbf{Pullback.} Allocate every nonzero entry of \(Y\) to the first chosen coordinate it meets. Entries assigned to \((i,j)\) form one slice with vector factor \(e_j\). Apply \(Z_i^{-1}\) to that vector and the other inverse matrices to its side factor. Divide by the input clearing scalar, once per slice. This gives rational slices of the original tensor.

If all trials were flat, take \(k=\min_i n_i\) and slice along a smallest mode. Return the empty list for zero. In all other cases §4 gives the lower endpoint from the previous trial or from nonvanishing. The search can stop early whenever the output inequalities can already be checked. This proves the mathematical part of Theorem A.

\subsection{8.1. Bit costs and verification}

Let \(P=\prod_i n_i\) and keep \(n=\sum_i n_i\). The product of input denominators has bit length at most one plus the total input bit length. It gives a polynomial bound on \(b\) in §6. We have \(n\le dP\), and each trial uses polynomially many updates with \(k\le P\).

Every permitted step has \(\alpha=1/q\) with \(q\le256W\). Its matrix has a common denominator \(q\,v^\top v\) at most \[
                          F=256Wn(64nW)^2.
\] After \(s\) updates a common denominator \(D\) of the frame entries satisfies \(D\le F^s\). All numerators have magnitude at most \(D\) by contraction. Then \(D^d X=(Dg)T\) is integral with entries bounded by \(P D^d\max|T(x)|\). These are polynomial \textbf{bit} bounds. The determinant product also has polynomial bit length, by multiplying the update factors. All exponents in the potential comparisons are polynomial.

For symmetric elimination, clear denominators first. Successive Schur entries are ratios of bordered minors to the eliminated principal minor. Zero rows can be omitted. Back substitution for the witness solves the same eliminated system with prescribed remaining coordinates. The determinant expansion bounds every minor of a size-\(l\) integer matrix with \(b'\)-bit entries by \(l!\,2^{lb'}\). This also bounds the bit lengths needed for inversion. The constant number of power iterations, rescaling and grid rounding preserve polynomial bit size.

Apply the polynomial-time lattice algorithm of §7 to the cleared inverses. Its output, hence \(Z_i\) and the dyadic prices, has polynomial bit length. Forming tensor entries, testing the finite thresholds and pulling back use polynomially many rational operations. Common denominators for products across modes are bounded by products of input denominators to these operations. Each transformed entry is a sum of at most \(P\) products of \(O(d)\) such factors. This completes the bit analysis.

To check an answer, expand the slices, check \(2u\le dk\), and, for \(k\ge2\), recompute the image from the supplied rational frame and input. For this last case check that the image is nonzero and flat at the threshold for \(k-1\). Use the zero or nonzero test for the other cases. No verification of the route to that image is needed.

\section{9. A support lemma and the cost of an extra mode}

A coordinate cover is a family \(C_i\subseteq A_i\) such that every supported tuple uses a member of some \(C_i\). Its cost is \(\sum_i|C_i|\).

\textbf{Plane lemma {[}4{]}.} On a plane, slice rank equals minimum coordinate cover cost, over every field and with arbitrary nonzero coefficients on the support.

One inequality follows by allocating entries as in §8. For the reverse, take a decomposition using \(m_i\) slices in mode \(i\). In that mode take the space of row vectors annihilating all \(m_i\) vector factors, using the bilinear coordinate pairing. Its codimension is at most \(m_i\). Order indices by increasing label. The possible first nonzero positions in this space miss at most \(m_i\) coordinates, by echelon form.

These missing positions cover. Otherwise choose a supported tuple consisting entirely of first positions. Contract against one witnessing row in each mode. The decomposition gives zero. In the original entries, only tuples with every label at least the corresponding chosen label can contribute. Equal zero sums force equality in every coordinate, so precisely one nonzero product survives. This contradiction works in every characteristic.

\subsection{Vector labels and a useful shortcut}

For a set of \(u\) vertices with integer vector labels, a linear functional with coefficients in \(\{0,\ldots,u^2\}\) preserves all distinctions among the vectors. Add one coordinate at a time. Each pair differing there forbids at most one multiplier, while equal new coordinates preserve earlier distinctions. Testing all choices is polynomial. Linear cancellation survives.

Pad original parts to equal size by isolated vertices. Append \(s\ge1\) modes, each indexed by all original tuples. On an edge use that tuple in each new mode. Unused tags are isolated. Give original vertex \((i,v)\) the label \(s e_{iv}\) and each new tag for \(x\) the label \(-\sum_i e_{i,x_i}\). Labels are injective within each mode and sum to zero. Compress as above. Cover cost is unchanged because any chosen tag can be replaced by its original first coordinate, and original covers still work. This proves an exact slice-rank representation for arbitrary partite cover instances with one or more extra modes. For the direct three-way result we must avoid spending even one.

\textbf{Comparison for higher orders.} For \(d\ge6\), tagging a \(k\)-partite \(k\)-uniform cover instance with \(k=d-1\) transfers the NP-hardness of {[}16, Theorem 1.4{]} to every fixed factor below \(k/2-1+1/(2k)\). This exceeds \(7/6\) in this range. Theorem B is useful especially in low orders. Theorem C preserves all modes.

For clarity, a weighted source gap \(B\) versus \(cB\) can use ordinary vertices here. For \(l\) vertices, cap weights at \((c+1)B\) and round up in units of \(\beta B/l\), with fixed \(\beta>0\). Replace each vertex by as many copies as its rounded units, expanding each edge to the full product of copies. A product is hit exactly when some endpoint has every copy chosen. The yes cost in original units increases by at most \(\beta B\), and no cost drops below \(cB\) in the no case. Choose \(c\) with room for this loss.

\section{10. Encoding parity in three modes}

Take \(m>0\) equations \(x\oplus y\oplus z=b\) with distinct variables in each. Let \(u\) be the least number of violations. We construct a binary three-way tensor of slice rank exactly \[
                              18m+6u.                           \tag{4}
\]

\textbf{Primary vertices.} Make three copies of each equation, cyclically rotating its variables among the parts \(0,1,2\). In each copy and part create a vertex for each pair (bit, sign). Use one formal coordinate per copy. The label in that coordinate is the signed length below, zero elsewhere. Interchange the two entries of part zero when \(b=0\).

{\small
\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Part & Bit 0 & Bit 1 & Source of the two lengths \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & 1 & 6 & \(1-0\) and \(10-4\) \\
1 & 3 & 10 & \(4-1\) and \(10-0\) \\
2 & 4 & 9 & \(4-0\) and \(10-1\) \\
\end{longtable}
}

Include the triples whose bits violate the equation and whose three signed lengths sum to zero. For \(b=1\) the relevant equalities are \(1+3=4\), \(1+9=10\), \(6+3=9\), \(6+4=10\). Interchanging the first pair changes the parity. In each violating bit triple the two opposite sign choices give disjoint edges.

\textbf{Consistency.} Join primary vertices in different parts naming the same variable with different bits. Such vertices come from distinct copies. Complete each pair to a triple by giving it its own leaf in the missing part. Give the leaf the negative sum of its endpoints\textquotesingle{} labels. A chosen leaf can always be replaced by one endpoint, so it suffices to optimize over primary vertices.

Within a part a primary label has one nonzero coordinate and a leaf has two. In a leaf the two magnitudes identify the parts because the length lists are disjoint. The coordinates recover the copies, hence the right sides, and each signed value recovers its bit and sign. This proves injectivity. Inactive pair slots can also be included. There are \(O(m^2)\) vertices per part, and the compression of §9 gives integer labels of magnitude \(O(m^5)\).

\section{11. The exact count and the direct gap}

An assignment covers all primary vertices with the wrong bit. In every violated copy also cover the remaining two vertices in the first part. This costs six per copy plus two per violated copy and hits both kinds of edges. It gives the upper bound in (4).

For the reverse bound discard leaves by replacement. For each variable, the uncovered primary vertices either all have one bit, or all lie in one part. Indeed two different uncovered bits must occur in the same part, and together prohibit both bits elsewhere. Designate a variable as \textbf{fixed} in the first case and \textbf{free} in the second. An entirely covered variable can be fixed arbitrarily.

A fixed variable forces two covered vertices per appearance. Over the three rotations it costs at least six. A free variable forces all four vertices in each of the two other parts, at least eight. Write \(f\) for the number of free variables in an equation.

{\small
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Case
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Forced cost over three copies
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Reason for any extra cost
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(f=0\) & \(18\) or \(24\) & A violating assignment requires two additional hits per copy. \\
\(f=1\) & At least \(22\) & The base is \(20\). When the free variable is in its allowed part, one choice of its bit violates the equation, forcing two more hits. \\
\(f\ge2\) & At least \(22\) & The base alone is \(18+2f\). \\
\end{longtable}
}

Fill free variables with independent fair bits, once per variable. Each equation containing a free variable fails with probability \(1/2\). The expected charge \(18+6[\text{violation}]\) is then \(21\), within its forced cost. Summing proves (4) by averaging and the plane lemma.

For \(r=p/q<7/6\), take \(D=2(p+q)+5\). The parity hardness of {[}9, Definition 1 and Theorem 2, crediting Håstad{]} implies hardness for \(u\le m/D\) versus \(u\ge(1/2-1/D)m\). Use \[
 B=\lfloor(18+6/D)m\rfloor,\qquad
 p(18+6/D)<q(21-6/D).
\] The strict inequality follows from \(7q-6p\ge1\). Theorem B follows for three modes. Apply the tag construction of §9 for every larger fixed order. All tables and dense output dimensions are polynomial for fixed order.

\section{12. The sharp reduction in two steps}

A bipartite Unique Game has finite vertex classes \(A,B\) and a nonempty common alphabet \(J\). Draw a left vertex \(a\) and then a demand \((v,\pi)\) from its conditional law. Here \(v\in B\) and \(\pi\) permutes \(J\). A labeling \((l,r)\) scores the probability that \(\pi(l(a))=r(v)\). Use rational probabilities. Uniform edge sampling is included. Isolated vertices of mass zero have arbitrary conditional laws. The value is the maximum score.

\textbf{External promise.} For arbitrarily small fixed positive tolerances \(\eta,\xi\), some fixed finite alphabet makes it NP-hard to distinguish value at least \(1-\eta\) from value at most \(\xi\). We prove a reduction starting at this promise. Recent work on its complexity is discussed in §25. No assertion about that work is needed for the implication from the promise.

Fix \(d\ge3\) and \(1\le r<d/2\), now using \(r\) for the desired approximation factor. Choose \(h>1\) integral and \(u=1/h\) so small that \[
         r\left(2/d+(5d+1)u\right)<1-(2d+3)u.                \tag{5}
\] We first produce a weighted partite instance, with distribution \(w_i\) on the vertices of each part, and a law \(\Pi\) supported on its edges. In the yes case it has a cover of cost at most \(a=2/d+(4d+1)u\). In the no case, for \textbf{all} functions \(f_i:V\to[0,1]\), \[
 b\ \le\ \underbrace{\sum_{i,v}w_i(v)(1-f_i(v))}_{\mathcal L(f)}
          +\Lambda\,\mathbb E_{e\sim\Pi}\prod_i f_i(e_i),
          \qquad b=1-2u .                                   \tag{6}
\] Here \(\Lambda>0\) is fixed before the alphabet. The \(f_i\) measure omission from a cover. It matters that one edge law works for every choice of these functions.

Second, we replace the weighted instance by a plane support. After dividing costs by a common \(R\), the yes cost grows by at most \(du\) and the no bound loses at most \((2d+1)u\). This is the slack in (5).

\section{13. A game with good left vertices}

We will want most left vertices to satisfy \textbf{every} incident demand of positive conditional weight under a single labeling. The conversion from ordinary completeness is inexpensive for fixed tolerances.

Replace \(a\) by \((a,y_1,\ldots,y_s)\), using \(s\) independent samples of its conditional demands and the corresponding product weights. Join this copy to a uniformly chosen position of the list. Enumerate the lists deterministically. The probability language describes the weights of a finite object.

If a labeling originally loses at most \(\eta\), reuse its left labels on the copies. The mass of lists containing any failure is at most \(s\eta\) by the union bound. All remaining positive-mass copies satisfy all their demands.

\textbf{Adaptive choice of labels.} Conversely fix any right labeling. Given \(a\), each demand specifies a unique desired left label \(\pi^{-1}(r(v))\). Let \(p\) be its distribution and \(\hat p\) the empirical distribution in the list. The best adapted left label on that copy earns \(\max_j\hat p_j\). Independence gives \[
 \begin{aligned}
 \mathbb E\max_j\hat p_j
    &\le\max_j p_j+\mathbb E\|\hat p-p\|_2\\
    &\le\max_j p_j+
         \left(\frac1s\sum_j p_j(1-p_j)\right)^{1/2}
     \le\max_j p_j+s^{-1/2}.
 \end{aligned}
\] Averaging over \(a\) gives a copied value at most the original value plus \(s^{-1/2}\). This estimate is independent of \(|J|\).

For the rest of the weighted construction use the copied game, writing \(a\) for one of its left vertices. Section 19 supplies a fixed soundness tolerance \(\zeta>0\). Choose \(s\) so that \(s^{-1/2}\le\zeta/2\). The promises we need on the original game are then \[
                     \eta=u/s,\qquad \xi=\zeta/2.
\] The argument for soundness applies to each right labeling before maximizing, so the order in which a labeling and the sampled list become known causes no loss beyond the displayed term.

\section{14. A finite grid of query types}

Each part uses types \(t=0,\ldots,2h\) of value \(t/(dh)\). Give each positive type mass \(1/(dh)\) and put the remainder at zero. Write \(\mu\) for this law. Let \(\mathcal Z\) consist of tuples \(z=(t_i)\) with \(\sum_i t_i\ge dh\).

\textbf{Grid cover.} Any selection of types meeting all allowed tuples has total mass at least one across the parts. If some part is selected in full this holds. Otherwise let \(m_i\) be the largest omitted type in part \(i\). Then \(\sum_i m_i<dh\) and the selected mass is at least \(\sum_i(2h-m_i)/(dh)>1\).

The mean value summed over the parts is \[
                  d\,\mathbb E_\mu\frac{t}{dh}
                       =\frac2d+\frac1{dh}.
\] These two calculations explain the target factor. We need a bit test that realizes the small mean while retaining a usable version of the large cover cost.

\textbf{A column of bits.} For each allowed tuple build a random word \(Y\in\{0,1\}^d\) that always contains a one. First place \(t_i\) marks for part \(i\) in distinct slots among \(dh\) slots, filling uncovered slots first and then any remaining positions in that row. All slots are eventually covered. Pick a uniform slot and read off the marked rows.

With probability \(u\), replace this experiment by the uniform choice among the all-ones word and the \(d\) words with a single zero. The resulting law \(\omega_z\) has one-bit marginals depending only on the corresponding type, \[
            p_t=(1-u)t/(dh)+u\,d/(d+1)\in(0,1).
\] Each of the \(d+1\) distinguished words has mass at least \(c=u/(d+1)\).

An upward flip fixes one and turns zero to one with probability \(u\). The intermediate and final one-probabilities after one and two independent passes are \[
            q_t=p_t+(1-p_t)u,\qquad s_t=q_t+(1-q_t)u .
\] In particular \(s_t\le t/(dh)+3u\). The two passes will control total variation in the individual coordinates and the error of replacing whole columns.

\section{15. Weighted vertices and edges}

In each part use vertices \((t,a,x)\), where \(t\) is a type, \(a\) a copied left vertex and \(x\in\{0,1\}^J\). The cost distribution chooses \(t\sim\mu\), chooses \(a\) by its left law independently, and draws the bits of \(x\) independently with one-probability \(s_t\).

\textbf{Edge law \(\Pi\).} Perform the following finite experiment.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Draw a right vertex \(v\) from the game\textquotesingle s right marginal. Choose \(z=(t_i)\) uniformly in \(\mathcal Z\).
\item
  Independently for each right label \(j\in J\), draw a column from \(\omega_z\). Write \(X_i\) for row \(i\) of the resulting bit array.
\item
  In each part independently draw an incident arc \((a_i,v,\pi_i)\) from the conditional law given \(v\). Read \(X_i\) in left coordinates, so that coordinate \(l\) is \(X_i(\pi_i(l))\).
\item
  Give each row two independent passes of upward flips, independently across bits and parts, obtaining \(x_i\). Output the tuple of \((t_i,a_i,x_i)\).
\end{enumerate}

Use exactly the tuples of positive probability as edges. The type marginals in the cost distribution and in the edge law can differ. Conditional on a given type, averaging over the right vertex restores the left marginal, and the flipped row has the prescribed bit law.

\textbf{Completeness.} On the exceptional left vertices from §13 choose every string. At all others choose strings with bit one at the left label. Every positive-probability edge is hit. If none of its left vertices is exceptional, each queried label corresponds to the same right label. That column had a one, and upward flips preserve it. The cost is at most \[
        d\left(u+\mathbb E_\mu s_t\right)
        \le 2/d+1/(dh)+4du\le a .
\] The rest of the weighted argument proves (6). Its main analytic ingredient is a product estimate for correlated columns. We give a direct finite proof, using the \(d+1\) distinguished words to control its error. For the broader theory of low-influence correlation see Mossel {[}10{]}.

\section{16. Smoothing costs independent of string length}

Fix a type, write \(p=p_t\), \(q=q_t\) and let \(K\) average a function over one pass of upward flips. Let \(\mathbb E_p\) denote expectation on independent bits of bias \(p\). Write \(\partial_j f\) for the value at bit one minus the value at bit zero, with other bits unchanged. Put \(I_{q,j}(f)=\mathbb E_q|\partial_j f|^2\).

\textbf{One pass bounds total influence.} For \(0\le F\le1\), \[
        \sum_j I_{q,j}(KF)\le C_t=\frac1{(1-q)u^2}.              \tag{7}
\] Given input \(x\) and flipped word \(Y\), use the centered variables \(Y_j-u\) at the zero positions of \(x\), and zero at its ones. They are orthogonal with squared norms at most one. Their inner products with \(F(Y)\) at zero positions equal \(u\,\partial_j(KF)(x)\) by conditioning on the bit. Bessel\textquotesingle s inequality bounds the sum of their squares by one. Average in \(x\) with law \(q\). Each derivative is independent of its own input bit, giving (7).

\textbf{Another pass bounds a higher moment.} There exists \(e_t\in(0,1]\) such that for every nonnegative function \(f\), \[
                    \|Kf\|_{2+e_t,p}\le\|f\|_{2,q}.            \tag{8}
\] First consider one bit and normalize \(\mathbb E_q f^2=1\). Put \(X=Kf\), \(m=\mathbb E_p X\) and \(L=1/\min(q,1-q)\). Then \(0\le X\le L\) and \[
 1-\mathbb E_p X^2
   =(1-p)u(1-u)(f(1)-f(0))^2
   \ge (1-p)u(1-u)(1-m^2).
\] For \(0<e\le1\), \(X^e\le1+e(X-1)\). Also \(X^2(X-1)=(X-1)+(X+1)(X-1)^2\) and \(\mathbb E_p(X-1)^2\le2(1-m^2)\). Thus \(\mathbb E_p X^{2+e}\le1\) if \(2e(L+1)\le(1-p)u(1-u)\). Rescale, with zero norm immediate by full support.

\subsection{16.1. Tensorization and the cubic remainder}

For independent input coordinates the same exponent works for arbitrarily many bits. To see this, fix the first input bit \(x\) and write \(K_x\) for its output law. Let \(f_y\) denote the section at first output bit \(y\), and use \(K'\) for the remaining coordinates. With \(r=2+e_t\), Minkowski\textquotesingle s inequality and induction give \[
 \left\|\mathbb E_{y\sim K_x} K'f_y\right\|_{r,p}
         \le \mathbb E_{y\sim K_x}\|K'f_y\|_{r,p}
         \le \mathbb E_{y\sim K_x}\|f_y\|_{2,q}.
\] Taking the \(r\)-norm in \(x\) and applying the one-bit bound to \(y\mapsto\|f_y\|_{2,q}\) proves (8). The norm on the right becomes the \(2\)-norm of \(f\) by independence.

\textbf{Cubic estimate.} Suppose \(0\le f\le1\), with \(\sum_j I_{q,j}(f)\le C_t\) and \(\max_j I_{q,j}(f)\le\tau\). The derivative satisfies \[
               \partial_j(Kf)=(1-u)K(\partial_j f).
\] By (8) on \(|\partial_j f|\), and because \(|\partial_j(Kf)|\le1\) and \(2+e_t\le3\), \[
 \begin{aligned}
 \sum_j\mathbb E_p|\partial_j(Kf)|^3
     &\le \sum_j I_{q,j}(f)^{1+e_t/2}\\
     &\le C_t\,\tau^{e_t/2}.
 \end{aligned}\tag{9}
\] All estimates hold for every alphabet \(J\). Only finitely many types occur, so the right side tends uniformly to zero as \(\tau\) decreases.

In the application \(f\) will be an average over incident arcs of once-smoothed functions whose arguments have been permuted. For each coordinate, its squared derivative is bounded in expectation by the average of the corresponding squared derivatives by Jensen\textquotesingle s inequality. Permutations preserve the sum in (7). The second pass then produces exactly the \(Kf\) in (9).

\section{17. A single correlated column}

Let \(Y\) be a column as in §14 with law \(\omega\) and marginals \(p_i\). For \(F_i:\{0,1\}\to[0,1]\) let \(a_i=\mathbb E F_i(Y_i)\) and \(v_i=F_i(1)-F_i(0)\). Choose an integer \(B\ge3\) with \(Bc\ge32d\) and a number \(0<\alpha\le1/2\) with \(Bd\alpha\le1\). We claim \[
  \left(\prod_i a_i\right)^B
     \le\mathbb E\left(\prod_i F_i(Y_i)\right)^B
                   +\alpha^{-3}\sum_i |v_i|^3.               \tag{10}
\] If a mean is zero this follows immediately. If \(|v_i|\ge\alpha a_i\) for any \(i\), its error term alone covers the left side since \(\prod_j a_j\le a_i\le1\).

Otherwise put \(s_i=v_i/a_i\), \(t_i(y)=F_i(y)/a_i-1\). Each \(t_i\) is centered with \(|t_i|\le|s_i|\le\alpha\). Set \[
              X=\sum_i(t_i(Y_i)-2s_i^2),\qquad
              \mathbb E X=-2\sum_i s_i^2.
\] Compare \(X\) on the all-ones word and the word missing bit \(i\). Their difference is \(s_i\), and each has mass at least \(c\). Hence \(c s_i^2\le4\mathbb E X^2\). Adding and using the choice of \(B\) gives \(B\mathbb E X^2\ge8\sum_i s_i^2\).

Since \(\log(1+t)\ge t-2s^2\) for \(|t|\le|s|\le1/2\) and \(BX\ge-2Bd\alpha\ge-2\), \[
      \left(\prod_i(1+t_i(Y_i))\right)^B
            \ge \exp(BX)\ge(1+BX/2)^2 .
\] The last expression has expectation at least one by the mean and second moment just computed. Multiplying by \((\prod_i a_i)^B\) proves (10). The special words supply precisely the variation needed to compensate for the negative quadratic terms.

\section{18. Replacing columns}

Take \(|J|\) independent columns with the same law \(\omega\) as in §17. Denote their rows by \(X_i\). Each row has independent coordinates. Different rows can be correlated. For arbitrary functions \(g_i:\{0,1\}^J\to[0,1]\), \[
 \left(\prod_i\mathbb E_{p_i}g_i\right)^B
   \le \mathbb E\prod_i g_i(X_i)
      +\alpha^{-3}\sum_{i,j}\mathbb E_{p_i}|\partial_j g_i|^3 .   \tag{11}
\]

To prove this keep the \(B\)-th power on the product inside the expectation temporarily. Fix all columns but \(j\) and apply (10) to the \(d\) remaining one-bit functions. The left side is the powered product after averaging each row function over its \(j\)th bit separately. Thus replacing a column by marginal averages increases the expected powered product by at most the corresponding cubic error.

Now average over the other columns. The error for a particular row uses only its marginal. Averaging out one coordinate cannot increase the remaining cubic errors, because derivatives in other coordinates commute with that averaging and \(|\cdot|^3\) is convex. Replace all columns. The final product is a constant, the left side of (11). The original powered product is at most its first power, proving (11).

\textbf{Uniform positive intersection.} Apply (11) to \(g_i=Kf_i\) at an allowed type tuple, with \(p_i=p_{t_i}\). Suppose the hypotheses of (9) hold with the corresponding \(q_{t_i},C_{t_i}\), and \(\mathbb E_{q_{t_i}} f_i\ge u\) for all \(i\). Choose \(\tau>0\) so small that \[
       \alpha^{-3}d\sum_t C_t\,\tau^{e_t/2}\le u^{dB}/2.
\] Since \(\mathbb E_{p_i} Kf_i=\mathbb E_{q_{t_i}}f_i\), it follows that \[
                      \mathbb E\prod_i(Kf_i)(X_i)
                              \ge\gamma=u^{dB}/2.             \tag{12}
\] The constants work for every allowed tuple, every game, and every finite alphabet. Only the test parameters were used.

\section{19. Decoding from influence}

Fix arbitrary omissions \(F_i(t,a,x)\in[0,1]\). Put \(h_{ita}=K F_i(t,a,\cdot)\). At a right vertex \(v\) let \[
       f_{itv}(x)=\mathbb E_{(a,v,\pi)\mid v}h_{ita}(x\circ\pi),
       \quad m_{itv}=\mathbb E_{q_t} f_{itv}.
\] The conditional mean product of omissions at tuple \(z\) equals \(\mathbb E\prod_i(K f_{i,t_i,v})(X_i)\), by independence of incident arcs and flips and invariance under coordinate permutations. Average this over \(z\) to get \(A_v\). The local cost \(P_v=\sum_i\mathbb E_{t\sim\mu}(1-m_{itv})\) averages over \(v\) to \(\mathcal L(F)\).

Give each left label the score \(Q_a(j)=\sum_{i,t} I_{q_t,j}(h_{ita})\). By (7) the total at \(a\) is at most \(M=d\sum_t C_t\). At \(v\) take \[
              L_v=\max_j\mathbb E_{(a,v,\pi)\mid v}Q_a(\pi^{-1}j).
\] Each individual influence of \(f_{itv}\) is at most \(L_v\). Choose maximizing right labels. At each \(a\) the average score on their requested left labels is at most \(M\) times the best probability of guessing the request. Thus \(\mathbb E_v L_v\le M\zeta\) in a game of value at most \(\zeta\).

If \(P_v<1-u\), the types with \(m_{itv}<u\) cannot hit every allowed tuple by §14. Choose a missed tuple. If also \(L_v<\tau\), (12) gives \(A_v\ge\gamma/|\mathcal Z|\). Hence always \[
                  1-u\le P_v+(|\mathcal Z|/\gamma)A_v+L_v/\tau .
\] Take \(\zeta=\tau u/(M+1)\) and average. This proves (6) with \(\Lambda=|\mathcal Z|/\gamma\). In particular the law \(\Pi\) is fixed before the omissions are chosen. This last feature allows us to average (6) over another experiment.

\section{20. Making a plane without adding a mode}

We now prove a general transfer for any weighted instance as in §12. Let \(n\) be the number of vertices per part, padding by vertices of probability zero if necessary. Fix the slack \(\delta>0\) and penalty \(\Lambda>0\). For Theorem C take \(\delta=u\). Our construction uses only the support and the vertex weights once the constants are fixed. In particular it never consults the law in (6).

\textbf{Transfer lemma.} One can construct a plane support in \(d\) modes of common size \(N=O_{d,\delta,\Lambda}((n+1)^8)\) and a rational \(R>0\) with the following guarantees.

{\small
\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Input condition & Minimum cover cost on the plane \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Weighted cover of cost at most \(a\) & At most \(R(a+d\delta)\) \\
Bound (6) with \(b,\Lambda\) & At least \(R(b-(2d+1)\delta)\) \\
\end{longtable}
}

Use the cyclic group \(G=\mathbb Z/N\mathbb Z\) for each mode. For each \(i\) color every position by a vertex \(c_i(x)\). With \(L=\lfloor N/(4d)\rfloor\), put an entry one exactly when \[
       x_i\in[-L,L]\ \text{for all }i,\qquad
       \sum_i x_i=0\text{ in }G,\qquad
       (c_i(x_i))_i\text{ is an edge}.                       \tag{13}
\] Use zero everywhere else. The interval embeds in \(G\), and \(dL<N\) prevents a nonzero multiple of \(N\) in the sum. Choose integer representatives agreeing with this interval and distinct on the whole group.

\textbf{Why simple replication is insufficient.} If we only replace each vertex by many copies, a cover of (13) can make choices inside a color based on the arithmetic of the positions. We need to control \emph{every subset} of each color. We make normalized color indicators nearly uniform on every nontrivial character. Then we replace selected subsets by bounded functions that reproduce their mass and approximately preserve counts of zero sums. A final correlated sampler gives the correct individual counts even at the ends of the interval.

The Fourier argument below uses standard ideas of transference and smoothing. See {[}11,12{]} for the exponential construction and the analytic context.

\subsection{20.1. A deterministic coloring}

Use a prime \(p=m+1\) and \(N=mp\). Identify \(G\) with \(\mathbb Z/m\mathbb Z\times\mathbb F_p\) by the Chinese remainder theorem. For a primitive root \(g\) of \(\mathbb F_p\) use the \(p\) disjoint translates of Ruzsa\textquotesingle s graph {[}11{]}, \[
                 B_a=\{(j,g^j+a):j\in\mathbb Z/m\mathbb Z\}.
\] They partition \(G\). In one block all ordered differences of distinct points are different. Indeed the first difference \(s\ne0\) leaves a second difference \((g^s-1)g^j\), which determines \(j\). For any nontrivial character \(\chi\), expand the squared character sum. There are \(m\) diagonal terms, and \(m(m-1)\) distinct nonzero differences. The sum over \emph{all} nonzero differences is \(-1\). Just \(2m-1\) differences are missing. Hence \[
                  \left|\sum_{x\in B_a}\chi(x)\right|^2\le3m.
\] A union of whole blocks therefore has relative bias at most \(\sqrt{3/m}\), independently of the number of blocks in the union.

Choose an integer \(D\) with \(D\delta\ge2\) and set \(K=D(n+1)\), \(W=2(K+n)\). Take \(p\ge W\). In each part allocate blocks to vertices of weights \(w_v\) by rounding down \[
                       p\,\frac{K w_v+1}{K+n}
\] and distributing the remainder arbitrarily. The quotas sum to \(p\). Let \(P_v\) be the fraction assigned to vertex \(v\). Since \(1/p\le1/(2(K+n))\), we have \(P_v\ge1/W\) and \(w_v\le(1+\delta)P_v\). Thus for \(0\le y_v\le1\), \[
                   \sum_v P_v y_v\le\sum_v w_v y_v+\delta.    \tag{14}
\] Apply the preceding pointwise bound to \(1-y_v\) and use that both distributions sum to one. These inequalities remain true for any block table meeting the lower quotas. They apply even to vertices of weight zero.

\section{21. Two spectral cutoffs}

Use normalized Fourier coefficients \[
       \widehat f(r)=\mathbb E_{x\in G}f(x)\overline{\chi_r(x)},
       \qquad \chi_r(x)=\exp(2\pi\mathrm i rx/N).
\] Let \(\nu\) be a color indicator divided by its fraction \(P_v\). We have \(\mathbb E\nu=1\), \(0\le\nu\le W\), and \(|\widehat\nu(r)|\le\sigma\) for \(r\ne0\), provided \(m\sigma^2\ge3\). We can use a different such \(\nu\) for each function below.

For any \(0\le f\le\nu\) we have \(|\widehat f|\le1\) and \(\sum|\widehat f|^2\le W\) by Parseval. The more useful estimate on any frequency set \(S\) is \[
                  \sum_{r\in S}|\widehat f(r)|^2
                           \le 1+|S|\sigma .                   \tag{15}
\] Indeed, for \(P=\sum_{r\in S}a_r\chi_r\), the diagonal terms of \(\mathbb E\nu |P|^2\) give \(\sum|a_r|^2\), and the remaining terms are bounded by \(\sigma(\sum|a_r|)^2\). Thus this weighted second moment is at most \((1+|S|\sigma)\sum|a_r|^2\). Apply Cauchy--Schwarz to \(\mathbb E f\overline P\) with weight \(f\) and take \(a_r=\widehat f(r)\). Its value is the left side of (15), proving the claim even when it vanishes.

Choose \(0<\rho\le1\) with \(2W^2\sigma\le\rho^2\). Write \(S_t(f)=\{r:|\widehat f(r)|\ge t\}\).

\begin{itemize}
\tightlist
\item
  On \(S=S_{\rho/W}(f)\), (15) gives \(2|S|\sigma\le1+|S|\sigma\). Hence \(|S|\sigma\le1\), so every other dominated function has energy at most two on this same set.
\item
  On the smaller set \(S_\rho(f)\) the same energy bound gives \(|S_\rho(f)|\le2/\rho^2\), independent of \(n\).
\end{itemize}

We use the first fact to count edges and the second to choose short shifts.

\section{22. A bounded function with controlled support}

Take a short interval of shifts \(J_0=\{0,\ldots,H\}\subset G\). Split the unit circle into \(M\) cells of diameter at most \(\rho\) and let \(Q=M^{\lceil2/\rho^2\rceil}\). Color the shifts by the cells of their character values at all frequencies in \(S_\rho(f)\). Some nonempty class \(A\) has size at least \((H+1)/Q\). Suppose \[
                      N\sigma Q\le(H+1)\rho.                   \tag{16}
\] Define \[
             g(x)=\frac1{1+\rho}\mathbb E_{a,b\in A}f(x-a+b),
\] with independent uniform \(a,b\). Then \((1+\rho)\sum g=\sum f\). If \(f\) vanishes outside \([-L,L]\), then \(g\) vanishes outside \([-L-H,L+H]\) modulo \(N\).

\textbf{Range.} The Fourier multiplier of the average before division is \(|m_A(r)|^2\), where \(m_A(r)=\mathbb E_{a\in A}\chi_r(a)\). These nonnegative multipliers sum to \(N/|A|\) by orthogonality. Replacing \(f\) by its majorant \(\nu\) bounds the average at every point by \[
                   1+\sigma N/|A|\le1+\rho .
\] Thus \(0\le g\le1\), even for subsets of very sparse colors.

\textbf{Fourier error.} The multiplier after division belongs to \([0,1]\), so \(|\widehat g|\le|\widehat f|\). At a frequency in \(S_\rho(f)\) all the phases on \(A\) are within \(\rho\) of each other. Consequently \(|m_A(r)|\ge1-\rho\). Dividing its square by \(1+\rho\) leaves a multiplier at least \(1-3\rho\). Outside this set \(|\widehat f|<\rho\). We have proved \[
             |\widehat f-\widehat g|\le3\rho,
             \qquad |\widehat f-\widehat g|\le2|\widehat f|.
\] The class \(A\) can depend on the function, including the unknown cover. None of the classes is used in producing the tensor.

\subsection{22.1. Counting zero sums}

For functions \(f_1,\ldots,f_d\) as above write \[
 \mathcal N(f)=\sum_{x_1+\cdots+x_d=0}\prod_i f_i(x_i)
              =N^{d-1}\sum_r\prod_i\widehat f_i(r).
\] The second equality is character orthogonality. If \(g_i\) are the bounded functions of §22, then \[
              |\mathcal N(f)-\mathcal N(g)|
                         \le 8d\rho\,N^{d-1}.                \tag{17}
\] Telescope the product in frequency space, changing one factor at a time. At the step for \(i\) use the fact that the other factors have not increased in magnitude. Keep two distinct other factors \(j,k\) and bound all remaining magnitudes by one. This uses \(d\ge3\).

Split the sum of \[
       |\widehat f_i-\widehat g_i|\,|\widehat f_j|\,|\widehat f_k|
\] at \(S=S_{\rho/W}(f_i)\). On \(S\) the error is at most \(3\rho\), and each of the two remaining functions has squared energy there at most two by §21. Cauchy--Schwarz gives a contribution at most \(6\rho\). On the complement the error is at most \(2\rho/W\), and both full squared energies are at most \(W\). This contributes at most \(2\rho\). Summation proves (17).

\textbf{Application to an edge.} Let \(C_i\) be any cover of (13). Fix a source edge \(e\) and put \[
        f_i(x)=\frac{[x\in[-L,L]\setminus C_i]\,[c_i(x)=e_i]}
                        {P_{i,e_i}} .
\] Here \(P_{i,v}\) denotes the fraction of color \(v\) in part \(i\). Each \(f_i\) has the required majorant and \(\mathcal N(f)=0\). A surviving product would be an uncovered entry of (13). Therefore the models satisfy \(\mathcal N(g)\le8d\rho N^{d-1}\).

We still need an experiment whose single-coordinate marginals recover the omitted mass while its products are bounded by (17). Uniform sampling of zero sums restricted to a short interval need not give uniform marginals.

\section{23. A padded sampler}

Set \(P=L+(d+1)H\) and assume \(2P<N\). Use the permutations of §8 on \([-P,P]\). Choose \(t\) uniformly in that interval and independent uniform shifts \(u_i\in\{0,\ldots,H\}\). With a distinguished coordinate \(i_0\) output \[
           X_i=p_i(t)+u_i-[i=i_0]\sum_j u_j \pmod N .
\] The sum is zero. For fixed shifts the displacement of every coordinate has magnitude at most \(dH\). Hence its translated interval contains \([-L-H,L+H]\) and has no repeated residues. For \(g\) supported on this inner interval, \[
                 \mathbb E g(X_i)=\frac{\sum_x g(x)}{2P+1}.
\] For fixed \(t\), the coordinates other than \(i_0\) determine their shifts. Any tuple therefore has probability at most \((H+1)^{-(d-1)}\). In the edge application of §22.1, \[
          \mathbb E\prod_i g_i(X_i)
                  \le8d\rho\left(\frac{N}{H+1}\right)^{d-1}
                  =:\varepsilon .                            \tag{18}
\]

\textbf{Calibration.} For a subset \(B_i\) of the short interval take a separate model \(g_{iv}\) for each color, starting with \([x\in B_i][c_i(x)=v]/P_{i,v}\). Define \(R=(1+\rho)(2P+1)\). The mass identity in §22 and the marginals here give \[
       \frac{|B_i|}{R}
          =\sum_v P_{i,v}\mathbb E g_{iv}(X_i)
          \le\sum_v w_i(v)\mathbb E g_{iv}(X_i)+\delta .       \tag{19}
\] The inequality follows from (14). The same sampler works for all subsets and colors.

For a source cover, choose in the short interval every position with a chosen color. This covers (13). The models for unchosen colors vanish by the mass identity and nonnegativity. Using the range bound for chosen colors in (19) gives total cost at most \(R(a+d\delta)\).

\section{24. Soundness, parameters and size}

For any cover \(C\) of (13) take \(B_i=[-L,L]\setminus C_i\) in (19). At each outcome \(X\) apply (6) to \(v\mapsto g_{iv}(X_i)\) and then average. By (18) for each edge and (19) for each part, \[
 \begin{aligned}
 b &\le\sum_i\left(1-\sum_v w_i(v)\mathbb E g_{iv}(X_i)\right)
                         +\Lambda\varepsilon\\
   &\le\frac{\sum_i|C_i|}{R}
        +d\left(1-\frac{2L+1}{R}+\delta\right)+\Lambda\varepsilon .
 \end{aligned}
\] Thus it suffices to have \(1-(2L+1)/R\le\delta\) and \(\Lambda\varepsilon\le\delta\).

\textbf{Constants.} Retain \(D\ge1\) with \(D\delta\ge2\) and put \(T_0=4d(d+1)D\). Choose an integer \(U\ge D\) large enough that \(8d\Lambda T_0^{d-1}\le U\delta\). Set \(\rho=1/U\). With \(Q\) as in §22 take an integer \[
                     Y\ge\max(2U^2,T_0 Q U).
\] Only now use \(n\), setting \(W=2(D(n+1)+n)\) and \(\sigma=1/(Y W^2)\). Put \(C_0=3Y^2W^4\). By Bertrand\textquotesingle s postulate choose a prime \(C_0<p\le2C_0\). Use \(m=p-1\), \(N=mp\) and \(H=\lfloor N/T_0\rfloor\).

This gives \(p\ge W\), \(m\sigma^2\ge3\) and \(2W^2\sigma\le\rho^2\). Since \(N/(H+1)\le T_0\), (16) holds and \(\Lambda\varepsilon\le\delta\). Moreover \((d+1)HD\le L\), so \(P\le2L\) and \(2P<N\). The relative loss in passing from \(2L+1\) to \(R\) is at most \(1/D+\rho\le\delta\). This proves the transfer lemma.

\subsection{24.1. Polynomial construction for a fixed factor}

The count of positions \textbf{per mode} satisfies \[
              N\le36Y^4(2(D+1))^8(n+1)^8 .
\] This exponent is in the number of weighted vertices per part. It is not a bound of degree eight in the original game size. In terms of the original vertex classes, alphabet and list length of §13, one may take \[
        n=(2h+1)|A|\big(|B|\,|J|!\big)^s\,2^{|J|}.
\] This includes zero-mass lists and strings. For fixed \(d,r\), all constants through \(s\) and the gap tolerances can be chosen before \(J\). For every fixed finite \(J\), \(n\) is polynomial in the explicit game size.

The instance uses rational probabilities. For §14 the formal construction chooses a finite table of \(dh\) bit columns for each type tuple, then applies the special-word mixture. These tables are constants. Any filling that covers all slots and has the prescribed row counts works by the same argument. Construct the vertex weights and edge support by enumerating the finite experiments with rational arithmetic, ignoring zero-mass outcomes. Conditioning at a zero-mass right vertex has no effect. Products of a polynomial number of rationals and sums of polynomially many such products have polynomial bit size here. The list length, alphabet, grid and number of parts are fixed. The analytic tolerances used in the proof need not be evaluated on any input.

Trial division finds the prime in the stated range. Testing candidates by enumerating their powers finds the primitive root, again polynomial because the range itself is polynomial. Tables for the colors use rational floors and distributing leftovers. Enumerate (13) over \(N^d\) positions. No search for a cover, smoothing set or satisfying labeling is part of this algorithm.

\textbf{Conclusion.} Use \(\delta=u\) and the weighted instance from Sections 13--19. By the transfer lemma and §9, the yes bound is \(R(2/d+(5d+1)u)\) and the no bound is at least \(R(1-(2d+3)u)\). Take \(B\) to be the floor of the first quantity. Since \(Y\ge T_0\ge4d(d+1)\), we have \(N\ge4d^2\), \(L\ge d\) and \(R\ge2d+1\). Thus \(B\ge1\). Both quantities are rational and (5) gives strict separation after multiplying by \(r\). This proves Theorem C.

The constants are very large. The reduction proves an asymptotic complexity statement. It is unsuitable for generating practical benchmark instances at near-threshold ratios.

\section{25. Scope and verification}

\subsection{How to read the assumptions}

Theorem A is unconditional. Theorem B uses a published NP-hardness theorem. Theorem C is a reduction from the explicit two-sided game promise in §12. That promise concerns the mass of satisfied edges. The stronger left-vertex condition used for completeness in §15 follows here by §13. Readers familiar with {[}7, §6{]} may recognize this condition.

Moshkovitz discusses the recent OpenAI manuscript on Unique Games {[}13{]}. We have not independently checked the claimed proof of source hardness. The mathematical implication here is stated so that anyone accepting hardness for the promise in §12 can immediately infer NP-hardness below \(d/2\). Nothing about that implication affects the direct \(7/6\) result.

The lower bounds concern exact entries and the ordinary slice rank of one tensor. They apply to all fields because the output is binary and the plane lemma is field independent. We make no general algorithmic claim over positive characteristic, and no claim about approximation of powers under errors in the entries. For nearby asymptotic problems see {[}14,15{]}.

\subsection{Formal statements}

The accompanying Lean 4 project uses the namespace \texttt{SliceGap}. In the following table, theorem names are relative to that namespace.

{\small
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Entry point
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What to inspect
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{Scale.approximation} & Rational slices and simultaneous bounds over characteristic zero \\
\texttt{Scale.checked} & Soundness of a proposed decomposition with endpoint evidence \\
\texttt{Scale.Path.storage} & A common frame denominator, numerator bounds and clearing the entire image \\
\texttt{exact\_parity} & Exact minimum in (4) \\
\texttt{below\_seven\_sixths} and \texttt{higher\_gap} & Parity promises in three and more modes \\
\texttt{Sharp.threshold} & Positive tolerances chosen before the alphabet \\
\texttt{Sharp.Setup.construction} & The gap for any admissible tables and generator \\
\texttt{Sharp.Setup.rational\_cutoff} & Integer formula for the rational comparison \\
\end{longtable}
}

The formalization checks statements about finite objects and the real inequalities used to analyze them. It does not formalize complexity classes or verify the Python code. In particular the bit model, the use of the polynomial-time LLL algorithm, the cost of enumerations and the external hardness premises remain separate from the Lean proofs.

\subsection{25.1. Reproducing the calculation}

The companion repository contains \texttt{slice\_decomposition.py} and a separate verifier in \texttt{slice\_certificate.py}. Inputs are a tuple of mode sizes and a flat list of integers or fractions, with the last mode varying fastest. The following example uses only the Python standard library.

\begin{verbatim}
from itertools import product
from slice_decomposition import decompose
shape = (4, 4, 4)
T = [1 + (i == k) + (j == k)
     for i, j, k in product(range(4), repeat=3)]
trace = []
answer = decompose(shape, T, trace)
assert answer.verify(shape, T)
print(answer.lower, answer.upper)
\end{verbatim}

The interval is \([2,2]\). Trial one is flat immediately. In trial two an early test of the dual rows already succeeds after eight contractions. The slices found may differ from those in §1. A term records its zero-based mode, a vector and a row-major array on the remaining indices. The verifier recomputes the entries and the lower evidence, sharing elementary arithmetic and elimination routines with the search.

With \texttt{shortcuts=False}, upper exits for a nonzero tensor require low potential or the final dimension bound. On the two-by-two-by-two all-ones tensor this reaches the potential test after 173 updates. Using only the conservative step can be slow even in small dimensions. The code is a reference implementation intended for exact experiments.

\subsection{Methodology and contributions}

Joshua Nunley directed the research program and its priorities. OpenAI Codex (GPT-6) made substantial contributions to the mathematics, including the extraction and transfer arguments, developed the Lean proofs and examples, checked sources and prepared the text and PDF. Earlier working drafts were also AI-assisted. Their scalar estimate and preliminary gap constructions motivated the results here. The present proofs use an explicit decomposition, a finite correlation estimate and a deterministic cyclic partition.

The companion repository records the review process and verification logs. Machine checking does not establish that the formal definitions capture the intended claims. Human review of the mathematics, attribution, code and statements remains outstanding. No peer review or priority determination is claimed.

\section{References}

{[}1{]} Harm Derksen. \href{https://arxiv.org/abs/2002.08435}{The G-stable rank for tensors}. See Corollary 3.7, Proposition 4.9 and Theorem 5.2.

{[}2{]} Mahmut Levent Doğan, Keiya Sakabe and Michael Walter. \href{https://arxiv.org/abs/2609.06633}{Convex optimization on moment polytopes: Hadamard mirror descent and efficient algorithms for quantum functionals and other tensor parameters}. See Theorems 1.7 and 7.12 for reciprocal \(G\)-stable rank.

{[}3{]} Peter Bürgisser, Ankit Garg, Rafael Oliveira, Michael Walter and Avi Wigderson. \href{https://arxiv.org/abs/1711.08039}{Alternating minimization, scaling algorithms, and the null-cone problem from invariant theory}.

{[}4{]} Terence Tao and Will Sawin. \href{https://terrytao.wordpress.com/2016/08/24/notes-on-the-slice-rank-of-tensors/}{Notes on the ``slice rank'' of tensors}, 2016. Proposition 4 treats antichains. We only need integer planes.

{[}5{]} Markus Bläser, Christian Ikenmeyer, Vladimir Lysikov, Anurag Pandey and Frank-Olaf Schreyer. \href{https://arxiv.org/pdf/1911.02534\#page=33}{Variety Membership Testing, Algebraic Natural Proofs, and Geometric Complexity Theory}. See §8 on exact slice rank and covers.

{[}6{]} Venkatesan Guruswami and Rishi Saket. \href{https://people.eecs.berkeley.edu/~venkatg/pubs/papers/rpartite-icalp.pdf}{On the Inapproximability of Vertex Cover on k-Partite k-Uniform Hypergraphs}. See Theorems 1, 2 and 10, including the earlier rounding result of Lovász and integrality gap of Aharoni, Holzman and Krivelevich.

{[}7{]} Amit Kumar, Rajsekar Manokaran, Madhur Tulsiani and Nisheeth K. Vishnoi. \href{https://home.ttic.edu/~madhurt/Papers/csp-new.pdf\#page=15}{On LP-based Approximability for Strict CSPs}. See Definition 6.1 and Conjecture 6.2 for the game convention and strong variant.

{[}8{]} A. K. Lenstra, H. W. Lenstra Jr. and L. Lovász. \href{https://pub.math.leidenuniv.nl/~lenstrahw/PUBLICATIONS/1982f/art.pdf}{Factoring polynomials with rational coefficients}. Mathematische Annalen 261 (1982), 515--534. See Propositions 1.6 and 1.26 for reduced basis length and computational cost.

\subsection{References continued}

{[}9{]} Miroslav Chlebík and Janka Chlebíková. \href{https://pure.port.ac.uk/ws/portalfiles/portal/1887750/3DM_JOURNAL_revision_old.pdf\#page=4}{Complexity of approximating bounded variants of optimization problems}. \href{https://doi.org/10.1016/j.tcs.2005.11.029}{Theoretical Computer Science 354 (2006), 320--338}. See Definition 1 and Theorem 2 on page 4 of the linked manuscript.

{[}10{]} Elchanan Mossel. \href{https://arxiv.org/abs/math/0703683}{Gaussian Bounds for Noise Correlation of Functions}. Background on correlation in product spaces. Sections 16--18 give the special estimate used in this paper independently.

{[}11{]} Imre Z. Ruzsa. \href{https://doi.org/10.4064/aa-65-3-259-282}{Solving a linear equation in a set of integers I}. Acta Arithmetica 65 (1993), 259--282. See Theorem 4.4 for the exponential graph.

{[}12{]} Sean Prendiville. \href{https://arxiv.org/abs/1509.09200}{Four variants of the Fourier-analytic transference principle} and \href{https://arxiv.org/abs/2005.03484}{Solving equations in dense Sidon sets}. Background for Sections 20--23.

{[}13{]} OpenAI. \href{https://github.com/openai/math/blob/main/preprints/The-Unique-Games-Theorem-September-23-2026/paper.pdf}{The Unique Games Theorem}, 23 September 2026, preprint. See also Dana Moshkovitz, \href{https://eccc.weizmann.ac.il/report/2026/353/}{On The Proof of The Unique Games Conjecture}, ECCC TR26-353. We state our reduction separately from this proposed source theorem.

{[}14{]} Sayed Barez. \href{https://hexagonmath.org/2612.01299v1}{Tensor semistability and asymptotic slice rank over arbitrary fields}. Hexagon 2612.01299v1, 2026.

{[}15{]} Ruiqing Yan and Ting Gan. \href{https://arxiv.org/abs/2612.27001}{Approximate slice rank at finite and infinite places}. Preprint, 2026. The approximation there concerns powers with an error criterion.

{[}16{]} Venkatesan Guruswami, Sushant Sachdeva and Rishi Saket. \href{https://eccc.weizmann.ac.il/report/2013/071/}{Inapproximability of Minimum Vertex Cover on k-uniform k-partite Hypergraphs}, ECCC TR13-071. Theorem 1.4 gives the stronger comparison used after tagging in §9.
\end{document}